\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A one-bit protocol and symmetry obstructions for five sages in a row},
 pdfauthor={Zhihan Wang},pdfsubject={Combinatorics, anonymous communication}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\bd}{\bot}
\newcommand{\bag}{B}
\newcommand{\view}{V}
\newcommand{\ord}{\mathcal O}
\newcommand{\perm}{\mathfrak S}
\title{A one-bit protocol and symmetry obstructions\\for five sages in a row}
\author{Zhihan Wang}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Five named players see their immediate neighbours in a row. Each writes
one symbol, and only the multiplicities are announced. Can all five
recover the row using three symbols? We give a protocol in which just
one player asks a single yes-or-no question about the seat occupied,
chosen after seeing the neighbours. Everyone can decode even if the
answer is forgotten. For the four ordinary rules in our construction
we determine all sixteen completions using full seat information.
Among protocols transitive on the ordinary players, the one-bit
solution is unique up to equivalence. Under uniform seating the
minimum conditional entropy of the extra information in this class
is about $0.551$ bits. For the original problem without seat information,
every ternary solution would have trivial stabilizer under renaming
players, permuting symbols and reversing the row.
The construction and the sixteen-rule classification are formalized
in Lean. The larger exclusions use separate exhaustive computations.
\end{abstract}

\section{The question}
Khovanova and Knop~\cite{KK} ask how much of a seating order can be
communicated on anonymous slips. Their five-person row presents a
specific gap. With individually labelled seats, three symbols suffice.
Without labels, four suffice and at least three are necessary
\cite[Theorem~9 and Proposition~11]{KK}. Their Question~12 asks
whether three suffice without labels, a problem denoted by $5R3E$.

Write $p=p_0p_1p_2p_3p_4$ for a permutation of the five names
$0,1,2,3,4$. Seats are indexed from $0$ to $4$ from left to right.
The view at seat $i$ is $\view_i(p)=(p_{i-1},p_i,p_{i+1})$, with
$\bd$ for either missing neighbour. Everyone knows the names,
the orientation and the deterministic protocol. Each player privately writes one
symbol. The bag $\bag(p)$ of all five symbols is the only public
announcement. A protocol succeeds if every player can recover $p$
from the announcement and that player's private information.

We give two partial answers to Question~12. In the first, a referee
answers a private question. The other players see neither the question
nor the answer. In the second, we restrict the symmetries of any
solution to the original problem. Its existence remains open.

\begin{theorem}\label{th:bit}
Three symbols suffice if one designated player may ask one Boolean
question about their own seat, chosen as a function of the ordered
neighbours. Only the writing stage needs the answer. Three is optimal.
\end{theorem}

\begin{theorem}\label{th:rigid}
Suppose a ternary writing rule $f$ solves $5R3E$. If permutations
$\pi$ of the names and $\sigma$ of the symbols satisfy
\[
                   f(\pi v)=\sigma f(v)
          \qquad\text{for every possible view }v,
\]
then $\pi$ and $\sigma$ are both the identity. Here $\pi$ fixes $\bd$.
\end{theorem}

\section{Choosing which end to test}\label{sec:construction}
The four ordinary names form the group $\ord=\{0,1,2,3\}$ under
bitwise exclusive or, written $\oplus$. Extend $x\oplus y$ to
$y\in\{4,\bd\}$ by returning $y$. On the symbols $\{0,1,2\}$ put
\[
             \rho_0=\rho_3=\mathrm{id},
             \qquad \rho_1=\rho_2=(0\ 1).
\]
Player $x\in\ord$ with neighbours $l,r$ writes
$\rho_x(T_{x\oplus l,x\oplus r})$. The table on the left specifies
$T$. Dashes mark impossible inputs.
\[
\begin{array}{c|ccccc}
 T&1&2&3&4&\bd\\ \hline
 1&-&1&1&2&2\\
 2&2&-&0&2&0\\
 3&0&1&-&0&1\\
 4&1&2&1&-&0\\
 \bd&0&2&2&1&-
\end{array}
\qquad\qquad
\begin{array}{c|cc}
 A &\text{no}&\text{yes}\\ \hline
 1&1&2\\
 2&2&1\\
 3&1&0
\end{array}
\]
Player $4$, called the \emph{marked player}, writes $\rho_r(1)$ at
the left end and $\rho_l(0)$ at the right end. In the interior put
$d=l\oplus r$. Ask whether the right neighbour is at the right end
if $d=3$, and whether the left neighbour is at the left end otherwise.
Equivalently, the answer is
\[
       b=\begin{cases}
             [i=3] & l+r=3,\\
             [i=1] & l+r\ne 3.
          \end{cases}
\]
Write $\rho_l(A_{d,b})$. The question uses just the ordinary view to
select one of the two tests. No answer is needed at either end.

\begin{proof}[Proof of Theorem~\ref{th:bit}]
There are six candidate rows for each view. At an end two names are
fixed. In the interior one can place the visible triple in three ways
and order the two remaining names in two ways. Each player computes
the predicted bag for each candidate by applying the writing rules
to that row. This computation uses hypothetical seat numbers in each
candidate, so the actual seat and answer can be forgotten.

For instance, in row $12043$, player $4$ sees $0$ on the left and $3$
on the right. The answer is yes and the five slips are $20200$ in
seat order. Encoding the bag by its counts of $0,1,2$ gives
\[
\begin{array}{c|cccccc}
 p&04312&04321&10432&12043&20431&21043\\ \hline
 \bag(p)&(1,3,1)&(2,3,0)&(0,3,2)&(3,0,2)&(0,2,3)&(2,1,2).
\end{array}
\]
For the full check, start with an empty set. For each of the $120$
rows, compute the five slips and their bag, and for each $i$ insert
$(\view_i(p),\bag(p))$. The set has size $600$, so no two observations
coincide. This finite calculation is verified by the Lean kernel.

For optimality, fix the first two occupants. The first player has
a fixed view and writes a fixed symbol even with all seat labels.
With two symbols the other four slips have only five possible bags,
too few to distinguish the six completions. This is the counting
obstruction of~\cite{KK} in the present case.
\end{proof}

\section{The sixteen completions of the ordinary table}\label{sec:fixed}
Keep $T$ and the ordinary rules of Section~\ref{sec:construction}.
Allow the marked player to know the exact seat while writing and
decoding. A \emph{completion} is a choice of the marked writing rule.
It has $44$ entries, eight at the two ends and $12\cdot3$ at interior
views. Denote the completion of Theorem~\ref{th:bit} by $M_0$.

\begin{theorem}\label{th:complete}
Exactly sixteen completions succeed. Starting with $M_0$, one may
independently replace the symbol by $2$ at any subset of the four entries
\[
                      (l,i,r)=(l,2,3-l),\qquad l\in\ord .
\]
All sixteen permit decoding from the ordinary view and bag alone.
Only $M_0$ can be written using one Boolean answer. No fixed Boolean
function of the seat suffices, even if the full seat is known at decoding.
\end{theorem}

\begin{proof}
For necessity, give each entry $u$ of the marked table a list $L_u$
initially containing all three symbols. Two rows are \emph{comparable}
if some player has identical private information in both. For this
test the marked player's private information includes the seat.
For a row $p$ let $u(p)$ be its marked entry and $H(p)$ the bag of its
four ordinary slips.

Suppose $u\ne v$. Delete $c$ from $L_u$ if for every $e\in L_v$
there is a comparable pair of distinct rows $p,q$ with
\[
 u(p)=u,\qquad u(q)=v,\qquad
 H(p)+\{c\}=H(q)+\{e\}.
\]
Here $+$ adds multiplicities. The pair may depend on $e$. Each
deletion preserves every successful completion, since the actual
symbol at $v$ must still be in its list.

For example, let $u$ be the left end with neighbour $0$ and $v$ the
right end with neighbour $0$. The first deletion removes $2$ at $u$.
The following witnesses cover the three possibilities at $v$.
\[
\begin{array}{c|cc|c|c}
 e &p&q&\text{common observer}&\text{equal bag}\\ \hline
 0&40321&32104&2&(3,1,1)\\
 1&40132&13204&3&(1,1,3)\\
 2&40231&23104&3&(0,2,3)
\end{array}
\]
Repeating the deletion rule yields $40$ singleton lists containing
the values of $M_0$, and four lists $\{M_0(u),2\}$ at the stated entries.
The ancillary Lean file supplies an explicit certificate of $84$ deletions
with $100$ row-pair witnesses. The checker verifies comparability and
bag equality for each witness, and checks the final lists.
For sufficiency, the distinct-observation test of
Theorem~\ref{th:bit} gives $600$ in every one of the $16$ cases.

At any changed view the three seats now produce all three symbols.
Thus only $M_0$ can use a Boolean answer. At the ordered pair $(0,1)$
its outputs for seats $1,2,3$ are $2,1,1$, whereas at $(0,3)$ they
are $1,1,0$. No two seats agree at both views. A fixed Boolean
question would identify some two seats at every view.
\end{proof}

\section{Interchangeable ordinary players}\label{sec:transitive}
The need to test different ends persists in a larger class of rules.

Say that the ordinary rules are \emph{transitive} if there is a group
$G$ acting transitively on $\ord$ such that for each $g\in G$ some
permutation $\rho_g$ of the three symbols satisfies
\[
                    f(gv)=\rho_g f(v)
         \qquad\text{when the writer in }v\text{ is ordinary}.
\]
Here $G\leq\perm_4$ fixes $4$ and $\bd$. We impose no such relation on
the marked player. Ordinary players receive no seat information.
At least two symbols must occur among their outputs. Otherwise
there are at most three possible bags for the six rows seen by an
ordinary end observer. Consequently $\rho_g$ is unique and
$g\mapsto\rho_g$ is a homomorphism.

\begin{theorem}\label{th:unique}
With transitive ordinary rules, every successful ternary protocol
using one Boolean answer for the marked player induces the writing
table of Theorem~\ref{th:bit}, up to renaming players and symbols and
reversing the row. This holds even when the marked player retains the
answer for decoding. In particular, the question cannot be fixed in
advance independently of the neighbours.
\end{theorem}

We first reduce the ordinary rules to four cases.
\begin{lemma}\label{lem:group}
After relabelling, the ordinary writers are equivariant under translations
of either $\mathbb Z/4$ or $\ord$ with $\oplus$. In each case the symbol
action is trivial or generated by $(0\ 1)$.
\end{lemma}
\begin{proof}
A four-cycle gives the cyclic case. Otherwise let $K$ be the group of
the identity and three double transpositions in $\perm_4$. The action
on the three partitions into two pairs has kernel $K$.
Since $4$ divides $|G|$, $G$ cannot embed in $\perm_3$.
If $|G\cap K|=2$, the image of $G$ fixes the partition corresponding
to the unique nonidentity element of $G\cap K$. Hence $|G|\le4$.
A transitive action of order four is regular. In the absence of a
four-cycle, all three nonidentity elements would then be double
transpositions, a contradiction. Thus $G$ contains $K$.
The image of either regular group has order dividing both $4$ and
$6$. In the nontrivial case choose the kernel to be $\{0,2\}$ in the
cyclic group or $\{0,3\}$ in the Klein group, and name the interchanged
symbols $0,1$.
\end{proof}

\paragraph{The enumeration.}
In either group use $y-x$ for translation back by $x$, leaving
$4,\bd$ unchanged. An ordinary writer $x$ must output
\[
                         \rho_x(T_{l-x,r-x}).
\]
The $20$ off-diagonal entries are free variables. Give the marked
player the full seat at both stages. This introduces $44$ further
variables as in Section~\ref{sec:fixed}. Every Boolean protocol
induces a full-seat protocol by computing the answer from the seat and
view. This reduction also permits the question to vary arbitrarily
with the ordered neighbours.

Among the $\binom{120}{2}$ unordered pairs of distinct rows, $1164$
are comparable in this model. Impose the inequality of bags for each
such pair. The following table counts the resulting assignments
\emph{in fixed coordinates} for each normalized action. It counts
tables, not isomorphism classes. Section~\ref{sec:search} specifies
the exhaustive search.
\begin{center}
\begin{tabular}{llrr}
\toprule
Translations & Symbol action & Search nodes & Successful tables\\
\midrule
Cyclic & trivial & $1\,335\,933\,280$ &0\\
Cyclic & nontrivial & $1\,112\,487\,726$ &0\\
Klein & trivial & $1\,907\,687\,116$ &0\\
Klein & nontrivial & $1\,611\,495\,199$ &136\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Description of all 136 tables.}
Use the eight transformations generated by exchanging ordinary names
$1,2$, exchanging symbols $0,1$, and reversing the row. These operations
commute. The sixteen completions in Theorem~\ref{th:complete} give
$128$ distinct tables under these transformations. A second example
gives the other eight. Its ordinary table, read in row order omitting
the diagonal, is
\[
                   1210\quad0100\quad2012\quad1220\quad2102 .
\]
The marked outputs at the left and right ends are respectively
$\rho_r(2)$ and $\rho_l(1)$. In the interior apply $\rho_l$ to the
entry in the following array.
\[
\begin{array}{c|ccc}
 l\oplus r\ \backslash\ i &1&2&3\\ \hline
 1&0&0&2\\
 2&1&2&1\\
 3&2&0&0
\end{array}
\]
The two families are disjoint. Equality of the generated set with
the search output can be checked by comparing all five slips on each
row, since every input of every table occurs.

\begin{proof}[Proof of Theorem~\ref{th:unique}]
The first family gives eight tables with a one-bit implementation,
by Theorem~\ref{th:complete}. In the second example, each ordered
interior view uses exactly two outputs. A Boolean answer that determines
the output must therefore be recoverable from the output and the view.
In rows $14023$ and $21403$, player $4$ sees the same pair $(1,0)$,
writes $1$, and hears the same counts $(1,2,2)$. Thus even retaining
the bit cannot suffice. This also rules out all seven transforms.
The argument about a fixed question in
Theorem~\ref{th:complete} is invariant under the three transformations.
\end{proof}

\subsection*{The amount of seat information}
Suppose the row is uniform. Let $V$ be the marked player's view, and
allow a private signal $S$ that is any deterministic function of $V$
and the seat. The player may use $S$ at both stages. Its conditional
entropy $H(S\mid V)$ measures information in bits, averaged over views.

\begin{corollary}\label{cor:entropy}
For transitive ordinary rules and three symbols, the minimum is
\[
           \min H(S\mid V)=\tfrac35\log_2 3-\tfrac25
                         \simeq 0.55098\ \text{bits}.
\]
The minimum is realized precisely by the one-bit writing tables up
to equivalence, using no redundant distinctions.
\end{corollary}
\begin{proof}
There are $20$ equally likely marked views, including $12$ interior
ones. Conditional on an interior view, seats $1,2,3$ are equiprobable.
Both families of tables above use at least two symbols at every
interior view. Thus the signal either splits the seats into classes
of sizes $1,2$ or distinguishes all three seats. The conditional
entropies are $\log_2 3-2/3$ and $\log_2 3$, respectively.
There is no uncertainty at an end. Consequently, if the signal
distinguishes all three seats at $t$ views, then
\[
       H(S\mid V)=\tfrac35\log_2 3-\tfrac25+\tfrac{t}{30}.
\]
For $t=0$ the two values at each interior view can be recoded as a
bit using that view alone. Theorems~\ref{th:bit} and~\ref{th:unique}
give attainability and uniqueness.
\end{proof}

The expected number of questions is a different quantity.
The protocol asks exactly once on the $72$ rows with player $4$ in
the interior and never on the other $48$. Each interior view requires
a distinction, so this average of $3/5$ questions is also minimal
when the decision to ask depends only on the view.

For each of the $136$ normalized writing tables we can minimize $t$
over the signals that implement it. The distribution is
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Minimum $t$ & 0 & 1 & 2 & 3 & 4\\
\midrule
Transforms of the sixteen completions & 8 & 32 & 48 & 32 & 8\\
Transforms of the second example & 0 & 0 & 0 & 0 & 8\\
\midrule
Total & 8 & 32 & 48 & 32 & 16\\
\bottomrule
\end{tabular}
\end{center}
In the first family each changed entry forces exactly one additional
three-way distinction, giving $8\binom4t$ tables. Decoding needs no
further information. In the second example the collision between
$14023$ and $21403$ occurs at seats $1$ and $2$ with the same output.
Seat $3$ gives a different output. All three seats must therefore
produce distinct signals at this view. Translation by the four
ordinary names gives the same obstruction at all four views with
$l\oplus r=1$. Giving the seat at these four views and the prescribed
slip at the others produces $600$ distinct observations, by direct
enumeration. Thus the need for additional information in the second
family arises at decoding.

\newpage
\section{Symmetries without seat information}\label{sec:names}
A successful ternary rule uses all three symbols by the counting
argument in Theorem~\ref{th:bit}. A permutation of names preserving
the rule up to a permutation of symbols therefore determines the latter
uniquely. These symmetries form a group. If any nonidentity name
symmetry exists, taking a suitable power gives one of prime order.
Its symbol permutation has order dividing that prime.

\begin{lemma}\label{lem:swap}
A single transposition of names cannot be a symmetry of a successful
ternary rule. This holds even with all seat labels.
\end{lemma}
\begin{proof}
Write the interchanged names as $x,y$ and place them last. For each
permutation $a,b,c$ of the other three names compare $abcxy$ with
$abcyx$. Player $a$ has the same view and seat in both. If the symbols
are fixed, the bags agree, a contradiction. Otherwise the symbol
permutation $\sigma$ is a transposition with unique fixed symbol $z$.
The first two writers see no $x$ or $y$ and must both write $z$.

Across the six rows $abcxy$, player $y$ has a fixed view and writes
a fixed symbol $t$. To distinguish the six rows, the two slips written
by $c,x$ must realize all six unordered pairs of symbols with repetition.
One of these pairs is $\{z,\sigma(t)\}$. The whole bag in that row is
$\{z,z,z,t,\sigma(t)\}$, which is fixed by $\sigma$. Exchanging $x,y$
now defeats player $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rigid}]
A three-cycle fixes two names. Seat them first. The leftmost writer
has a fixed view, so its symbol is fixed. A permutation of three
symbols of order dividing three with a fixed point is the identity.
The cycle changes the row but preserves its bag and the leftmost view.

For a five-cycle, the symbol permutation must again be trivial.
Renumber so that the cycle takes $01234$ to $12340$. Player $2$
has the same ordered neighbours in the two rows and cannot distinguish
them. Lemma~\ref{lem:swap} handles single transpositions.

It remains to exclude a double transposition. Up to renaming it is
$\pi=(0\ 1)(2\ 3)$, with $\sigma$ either the identity or $(0\ 1)$.
The $100$ views form $50$ pairs under $\pi$. Take one free symbol
per pair and determine its partner by $\sigma$. Of the $1260$ comparable
pairs of distinct rows, there are $630$ orbits to check.
The exhaustive search of Section~\ref{sec:search} has no solution
for either action. This completes the list of prime orders.
\end{proof}

\subsection*{Allowing reversal of the row}
\begin{corollary}\label{cor:orbit}
Every solution of $5R3E$ has exactly $1440$ distinct writing rules
in its orbit under renaming players, permuting symbols and reversing
the row. The number of successful writing rules is divisible by $1440$.
\end{corollary}
\begin{proof}
Let $J(l,x,r)=(r,x,l)$. If $f(\pi Jv)=\sigma f(v)$ for every view $v$,
applying the operation twice and using Theorem~\ref{th:rigid} gives
$\pi^2=\sigma^2=\mathrm{id}$. Up to renaming, $\pi$ is the identity,
$(0\ 1)$ or $(0\ 1)(2\ 3)$, and $\sigma$ is the identity or $(0\ 1)$.

When $\sigma$ is trivial, the two nontrivial choices of $\pi$ yield
immediate collisions. With $(0\ 1)$ the two rows $02134$ and $43021$
give player $2$ the same view. With $(0\ 1)(2\ 3)$ the rows $01243$
and $24301$ give player $4$ the same view. In each case one row is the
renamed reversal of the other, so the announcements coincide.
When $\sigma$ interchanges two symbols, each view fixed by $\pi J$
must produce the third symbol. There are six such views for the
transposition of names and four for the double transposition. The
searches below exclude both possibilities and both symbol actions
with reversal alone. Thus the stabilizer is trivial.
The three operations preserve success and act independently on the
problem, so the orbit has size $5!\,3!\,2=1440$.
\end{proof}

\newpage
\section{The finite searches}\label{sec:search}
Here is the complete search criterion for the two enumerations.
For a row $p$ list the five input entries selected by the protocol
and the symbol permutation at each entry. A pair of distinct rows
requires different bags precisely when some observer has the same
private observation in both. Generate these pairs directly by
comparing all rows. In the unlabelled case this gives $1260$ pairs.
Giving only player $4$ the seat leaves $1164$. The figures count each
pair once even if several observers could be confused.

\paragraph{Tests.}
Write $n_c(p)$ for the multiplicity of symbol $c$ in $p$'s bag.
Either choice of sign in $n_0(p)\pm 6n_1(p)$ encodes that bag
injectively. Indeed a difference in $n_0$ has absolute value at most
five, and $n_2$ follows from the total. For each comparable pair,
subtract the two codes and collect terms according to the free entry
that supplies each slip. This gives one requirement
\[
                    \sum_{j\in J} w_j(x_j)\ne 0 ,
             \qquad x_j\in\{0,1,2\}.
\]
The three weights at $j$ are obtained by substituting its three possible
symbols in all occurrences of that entry. The two occurrences of
a common observer cancel, so $|J|\le8$. A zero difference for every
assignment ends the search immediately.

\paragraph{Enumeration.}
Order the variables arbitrarily. Associate each test to its last
variable. After fixing a prefix of the variables, let $j$ be the next
variable and start with the set of all three symbols. For each test
ending at $j$ compute the sum $s$ of its preceding terms. Remove
each $c$ with $s+w_j(c)=0$. Recurse on every remaining symbol,
reporting each full assignment. Every deletion is necessary, and
every test has been enforced upon reaching a leaf. This proves
exhaustiveness by induction on the number of remaining variables.
The included orders are permutations checked at run time. They affect
only how soon a contradiction is found.

\paragraph{Reductions for the unlabelled search.}
When a symmetry is imposed, apply it to the whole pair of rows.
It preserves equality of bags, so one pair per orbit suffices.
A fixed view must write a symbol fixed by the symbol permutation.
With a trivial symbol action we may choose the first free symbol
to be $0$ and the next to be $0$ or $1$. With action $(0\ 1)$
we may take the first symbol distinct from $2$, if any, to be $0$.
These global renamings commute with the prescribed action.
We split the search into all normalized prefixes of length six,
$162$ in the first case and $365$ in the second. Counts below
refer to internal search nodes from these prefixes onwards.
\begin{center}
\begin{tabular}{llrrr}
\toprule
View action & Symbol action & Free entries & Tests & Search nodes\\
\midrule
$(0\ 1)(2\ 3)$& identity &50&580&$11\,866\,324\,716$\\
$(0\ 1)(2\ 3)$& $(0\ 1)$ &50&630&$18\,189\,953\,426$\\
$J$& identity &50&570&$70\,382\,749\,642$\\
$J$& $(0\ 1)$ &50&630&$74\,032\,392\,883$\\
$(0\ 1)J$& $(0\ 1)$ &47&639&$69\,876\,054$\\
$(0\ 1)(2\ 3)J$& $(0\ 1)$ &48&640&$285\,901\,000$\\
\bottomrule
\end{tabular}
\end{center}
The test count merges identical inequalities, including ones differing
by an overall sign. None of these searches reaches a full assignment.

\newpage
\section{Verification and scope}\label{sec:check}
The main question is still whether an asymmetric ternary rule can
work with no information about position. Corollary~\ref{cor:orbit}
leaves that case open. Theorem~\ref{th:unique} shows
that in the transitive class a single bit suffices and the choice
of question is forced up to the stated equivalences.

\paragraph{Formal verification.}
The ancillary file \path{FiveSages.lean} uses Lean~4.33.1~\cite{Lean}
and Mathlib~\cite{mathlib}. It proves Theorems~\ref{th:bit}
and~\ref{th:complete}, Lemma~\ref{lem:swap}, the three- and
five-cycle exclusions, and the two direct collisions for reversal
with a change of names. It models rows as bijections and bags by
symbol counts. The definition of successful decoding quantifies over
two arbitrary rows and observers with equal observations.
The positive checks and the deletion certificate use kernel reduction.
All declarations were replayed with \path{leanchecker}.

\paragraph{Exhaustive computations.}
The larger searches are separate computer-assisted proofs.
\path{free.c} implements the $64$-variable enumeration.
\path{verify.py} checks the direct rule, the information costs and both
families on all rows. The short script \path{completion.py} independently
reconstructs the sixteen completions by list deletion.
\path{symmetry.py} generates the unlabelled tests and \path{exclude.c}
performs the prefix searches. The absence of further solutions in these
computations is not asserted by the Lean file.

To reproduce the basic checks, run \texttt{python3 reproduce.py} in the
\path{anc/} directory with Python~3.10 or later. This script prepares
a fresh \path{replay/} directory with the two C99 listings, the data
and the verification files, then runs the two short Python checks.
The file \texttt{replay/README.txt} gives the Lean commands, instructions
for the full searches and their expected results.

\paragraph{Methodology.}
OpenAI Codex (GPT-6) was used to search the literature, find the
construction, develop the arguments, write and run the enumeration
and Lean code, and draft this manuscript. The formal verification and
the separate computations described above are automated checks.
No independent human verification is claimed.

\end{document}